\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.91]{helvet}
\usepackage{microtype,booktabs,array,tabularx,graphicx}
\usepackage{xcolor,fancyhdr,titlesec,enumitem}
\usepackage[font=small,labelfont={bf,sf},labelsep=period]{caption}
\usepackage[hyphens]{url}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{183249}
\definecolor{teal}{HTML}{006660}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Formal verification and cost estimates for two proposed L[1/2] ECDLP algorithms},
  pdfauthor={Md Al-Amin Khandaker},bookmarksnumbered=true}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\color{teal}\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{ink}}{\color{teal}\thesubsection}{.65em}{}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing*{\section}{0pt}{2.3ex plus .5ex}{1.0ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .3ex}{.7ex}
\titlespacing*{\paragraph}{0pt}{1.5ex plus .25ex}{.55em}
\setlist{leftmargin=*,itemsep=4pt,topsep=5pt,parsep=0pt}
\renewcommand{\arraystretch}{1.13}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\title{\vspace{-2.6em}\sffamily\bfseries\color{ink}Formal verification and cost estimates for two proposed $L[1/2]$ ECDLP algorithms}
\author{Md Al-Amin Khandaker}
\date{17 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Two December 2026 preprints report explicit subexponential bounds for the
elliptic curve discrete logarithm problem (ECDLP). We compare the statements
in Zhang's Lean archive with the claims in both papers and examine the
evidence for concrete costs. The archive establishes an existential
$L_q[1/2,c]$ upper bound for a different algorithm. It certifies neither
Zhang's constant $\sqrt{12}$ nor Kiltz's constant $2$. Finite SageMath
tests leave the general fourfold summation theorem and its application
unverified. A model for one numerical call at a 256-bit subgroup size
gives a base-two cost exponent of $6{,}997.17$. Neither this estimate nor
the large dimensions of the surrounding construction establish a lower
bound on total bit operations. The evidence reviewed here demonstrates
no operational break of NIST P-256, secp256k1 or NIST P-384.
\end{abstract}

\noindent\textbf{Subjects}\quad Number theory, computational complexity, cryptography and security.\\
\textbf{MSC 2020}\quad 94A60, 11Y16, 11G20, 68Q25.

\section{Claims and scope of the review}
For a field of size $q$ and a subgroup of order $\ell$, the rate parameter
$u$ can be either $q$ or $\ell$. We write
\mbox{$L_u[1/2,c]=\exp((c+o(1))\sqrt{\ln u\,\ln\ln u})$}.
The table reports each author's claim. The two explicit analyses suppress
factors $D_*=2^{O(\sqrt n)}$.

\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth}lL@{}}
\toprule
\textbf{Source} & \textbf{Reported time} & \textbf{Structure and scope}\\
\midrule
Zhang~\cite[Thm.~1.1]{Zhang2026}\newline\texttt{ec-dlog-lean-v1}
 & $L_q[1/2,c]$, $c>0$ & Existential constant. The archived proof uses an HKZ Gaussian routine~\cite{LeanArchive}.\\
\addlinespace
Zhang~\cite[Thm.~1.2]{Zhang2026}
 & $L_q[1/2,\sqrt{12}]$ & The local term $Y^6 n^{d/2}$ accompanies a separate $Y^{10}$ term in (10.5).\\
\addlinespace
Kiltz~\cite[Thm.~1.1]{Kiltz2026}
 & $L_\ell[1/2,2]$ & Kiltz attributes $Y^2 n^{d/2}$ to absorbed place values and $g$ digit levels versus up to $2g$ (\S1.1 and (2.4)).\\
\bottomrule
\end{tabularx}
\end{center}
Kiltz assumes known prime order, subgroup membership and a polynomial
bound on $\log q$ in terms of $\log\ell$. For general inputs he reports
$L_q[1/2,2]$ in expectation, or deterministically given a prime factorization
of the point or curve order~\cite[Cor.~1.2]{Kiltz2026}. The $42.3\%$
coefficient decrease at a common parameter implies no fixed-size speedup.

Both Hexagon records mark the works as primarily AI-generated with no
parts listed under human understanding~\cite{Zhang2026,Kiltz2026}.
Kiltz's PDF says most parts await human checking and understanding and
cautions against inferring a practical attack at 256 bits.

\paragraph{Provenance and disclosure of AI use}
Md Al-Amin Khandaker directed the study, designed the experiments,
oversaw the Lean replay and takes responsibility for the manuscript.
Gemini Neon assisted with review, modeling, scripts and drafting.
DeepSeek adapted the SageMath tests, ran the suite and incorporated logs.
OpenAI Codex inspected the formal specification and subsequently checked
sources, dependencies, numerical records and builds, and edited the text
and figures. These tasks do not constitute independent human verification.

\clearpage
\section{What the Lean archive certifies}
\label{sec:lean}
We checked \texttt{ec-dlog-lean-v1}~\cite{LeanArchive} under Lean
\texttt{v4.30.0-rc2} (see also~\cite[\S2.2]{Zhang2026}).
\begin{center}\small
\begin{tabular}{@{}ll@{}}
Archive & \texttt{da1a0f64cfafdffb6dc58934c458d2684a0ea0b2}\\
Mathlib & \texttt{5450b53e5ddc75d46418fabb605edbf36bd0beb6}
\end{tabular}
\end{center}

\paragraph{Build and dependencies}
The original \texttt{lake build ECSolve} ran $3{,}706$ jobs. The main audit
counted $508$ modules, $22{,}000$ constants and $15{,}442$ theorem entries.
We reused those compiled modules and built the $14$ optional refinements
and their aggregate import file separately. The archive's \texttt{Audit.lean}
then counted $522$ modules, $22{,}294$ constants and $15{,}653$ theorem
entries. The counts matched the release module by module. This dependency
check did not rebuild the main proofs.

The command \texttt{\#print axioms} returned only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound} for each of four
declarations. In \texttt{ECSolve} we checked
\texttt{elliptic\_discrete\_logarithm} and \texttt{order\_and\_logarithm}.
In \texttt{ECSolve.Tuned} we checked \texttt{one\_tape} and
\texttt{one\_tape\_log}. All $525$ Lean sources listed in the manifest matched their hashes.

\paragraph{The public statement}
In \texttt{Specification.lean} one finite deterministic \texttt{TM0.Machine}
and time bound must work for all valid binary inputs. These include long
Weierstrass models in characteristics $2$ and $3$. The final tape must give
the least nonnegative solution or report nonmembership without an order
or factorization promise. The second theorem also returns the order.
Neither type specifies a numerical $c$ or a cutoff for the eventual bound.

\paragraph{The Gaussian subroutine}
The single-tape lemmas in \texttt{Integration.lean} use $2\max(1,k)$ for
an existential $k\in\mathbb N$. The file \texttt{Gauss.lean} imports
\texttt{ECSolve.HKZRoutine}. For an $N$-bit request of dimension $d$
and requested precision $b$, \texttt{GaussTape.lean} defines the budget
\[
  \mathrm{Request.time}(C,u)=(N+b+2)^{C(d+1)}
   =2^{C(d+1)\log_2(N+b+2)} .
\]
This upper bound leaves the growth of $N+b$ open and permits tighter
analyses. In \texttt{TunedResult.lean} the rate constant still contains
an existential positive integer. Neither explicit constant is certified.

\paragraph{Separate checks for Theorem 1.2}
In \href{https://github.com/kzoacn/math/releases/tag/ec-dlog-sqrt12-v1}{\texttt{ec-dlog-sqrt12-v1}},
\texttt{LocalTape.lean} assumes a run confined to the specified region
with a return to the origin and \texttt{RateSqrtTwelve.lean} assumes
explicit eventual \texttt{Schedule} bounds, leaving the machine and its
end-to-end time bound unformalized~\cite[Section 10]{Zhang2026}.

\section{Evidence for the claims in Kiltz}
\label{sec:evidence}
\textbf{No part of Kiltz's algorithm is certified by the Lean results above.}
The SageMath checks sample particular identities and instances. Theorem~3.2
still requires expert review, in particular projective normality in
characteristic~$2$ (Section~4) and Zariski openness of the condition on
$\Delta$ after $\xi$-specialization (Section~15.1). Synchronization of restarts
across split \'etale components (Section~23.4) is a separate unresolved
issue in this review.

\begin{table}[!ht]
\centering\small\renewcommand{\arraystretch}{1.04}
\caption{Scope of the evidence. Each test result applies to the case examined.}
\label{tab:confidence}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.225\linewidth}LL@{}}
\toprule
\textbf{Object} & \textbf{Evidence} & \textbf{Limit}\\
\midrule
Zhang's archive & Lean build, dependencies and statement inspection & Existential bound for the archived algorithm only.\\
\addlinespace
Kiltz, Sections 4--15 and 23.4 & Six SageMath modules on selected cases & No general geometric proof or proof of synchronized restarts.\\
\addlinespace
Sections 16--21 and 23.1--23.3 & Experiment A on small primes and a numerical grid & No general proof of descent, composition or recovery.\\
\addlinespace
Appendices A--I & Experiments B and C on weights and precision & No uniform error bound validated. Experiment D models cost.\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Observed SageMath results}
The six SageMath~10.9 modules summarized in
Table~\ref{tab:confidence} ran from \texttt{verify\_kiltz\_sec4\_15.sage}. Module~1
checked a quadratic-form identity and found $a_*=49$ minimal for the
positivity test at $1\le i\le12$ (Section~\ref{sec:wrapper}).
Module~2 recorded a maximum residual of $4.72\times10^{-56}$ for
$B_{\mathrm{add}}$. For Proposition~6.1 at $h=2$, $w=(3,2)$, the
generic scaled residual was $2.16\times10^{-54}$.

The perturbed residual printed as zero in binary64, possibly through
underflow. The new formatter retains Sage precision for the scaled residual
and $|\omega\cdot F(0)|$. We tested the formatter on synthetic values only.

Module~3 tested trace identities over an integer polynomial ring and
modulo $16$ and $27$. The respective ranks $16$ and $9$ are nonunits.
Only the first vanishes. The fourth tested $U_S^4=I$ for $g_0=1,2$ at $L_0=4$
and a trace recurrence for $2\le g\le6$. Its coefficient comparison at
$g_0=4$ gave a ratio of $8$. The fifth reported $256$ distinct supports,
a degree-$24$ Segre intersection for $g_0=4$, $16$ pair valuations and
branch and trace checks modulo $t^{16}$. The final module used $m=3$.
It reached $\mathbb{F}_{2^{24}}$ in three splits and separately tested
$p=110{,}711>48^3$.

\paragraph{Experiment A}
The plane and matrix tests covered $\ell\in\{5,7,11\}$.
At $(\ell,x,r)=(5,3,7)$ the $7^4=2{,}401$ grid points gave a maximum
product residual of $1.81\times10^{-60}$ at $200$ bits. Magnitudes reached
$1.56\times10^{-60}$ on the $1{,}105$ points on the four hyperplanes
and were at least $2.02\times10^{-7}$ elsewhere.
For $r\in\{7,11,13,17,19,23\}$ the Chinese remainder test used floating-point
classification followed by exact polynomial comparisons. The reconstruction
matched the reference, the cubic coefficient vanished modulo $5$ and the
result matched $x=3$.

\paragraph{Experiment B}
Table~\ref{tab:lemma_a1} records the least degrees found in the tested
systems. The separate Appendix~J.3 check at $(A,B,d)=(4,17,2)$
gave $J_{\min}=10$ and $\mathrm{nnz}=5$ on the $15$ basis series.

\begin{table}[ht]
\centering\small
\caption{Lemma A.1. Here $\mathrm{nnz}$ counts nonzero weights and $D_w$ is their common denominator.}
\label{tab:lemma_a1}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}
\toprule
$(A,B,d)$ & Orbits & $H_d$ & $J_{\min}$ & $H_d/J_{\min}$ & $\mathrm{nnz}$ & $\log_2 D_w$ \\
\midrule
$(2,5,1)$    & 2   & 33       & 1   & 33.0  & 2  & 0.00 \\
$(2,5,2)$    & 3   & 66       & 2   & 33.0  & 2  & 0.00 \\
$(2,5,3)$    & 4   & 100      & 3   & 33.3  & 4  & 0.00 \\
$(4,17,1)$   & 5   & 385      & 5   & 77.0  & 4  & 0.00 \\
$(4,17,2)$   & 15  & 770      & 10  & 77.0  & 5  & 0.00 \\
$(4,17,3)$   & 35  & $1{,}156$  & 31  & 37.3  & 31 & 5.58 \\
$(8,65,1)$   & 17  & $5{,}633$  & 29  & 194.2 & 11 & 0.00 \\
$(8,65,2)$   & 153 & $11{,}266$ & 98  & 115.0 & 49 & 6.48 \\
$(16,257,1)$ & 65  & $88{,}065$ & 136 & 647.5 & 38 & 0.00 \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Experiment C}
At $80$ decimal digits, the degree-$36$ Chebyshev test ($37$ nodes)
gave $45.49$ bits of agreement with the one-dimensional reference and
$\log_2\|w\|_1=44.47$. The archived $94$-bit estimate was untested.
At degree $24$, \texttt{mpmath.iv} gave a maximum component width of
$1.44\times10^{-63}$. The midpoint differed from the reference by
$1.53\times10^{-8}$ in binary64. The width covers arithmetic on the supplied
intervals only. It bounds neither approximation error nor the degree-$36$ result.

\clearpage
\section{What the cost estimates measure}
\paragraph{Notation summary}
The source column refers to Kiltz~\cite{Kiltz2026}. The factor
$D_*=2^{O(\sqrt n)}$ can vary between occurrences (\S1.3).
Entries marked \emph{model} use a name or convention introduced in
this audit. A source pointer in such a row identifies the related
quantity in the paper.

\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}lL>{\raggedright\arraybackslash}p{.29\linewidth}@{}}
\toprule
\textbf{Notation} & \textbf{Meaning in Sections 4--5} & \textbf{Source or convention}\\
\midrule
$q,\ell$ & Field size and prime subgroup order & \S1, Thm.~1.1\\
$n_0,n$ & $\lceil\log_2\ell\rceil$ and the shifted size $n=n_0+3$ & $n_0$ model, $n$ in \S1.3\\
$a,d,g$ & Size parameter, block count and digit levels per block & (2.1)\\
$A_{\mathrm{rad}},B,Y$ & Auxiliary radix, digit base and block radix & (2.1)\\
$H_d$ & Weight index bound & \S2.1, Lemma A.1\\
\addlinespace
$g_0,N,b,\delta$ & Dimension, level, coordinate count and degree & \S4, opening display\\
$a_*,J_{\max},m_0$ & Auxiliary degree, grid threshold parameter and grid prime & \S5.2 and (5.4)\\
$s,r,k$ & Mark count, probe prime and extension field in Layer 1 & \S\S6, 14.1, 18.1\\
\addlinespace
$s_{\mathrm{total}}$ & Original lattice rank (paper's $s$) & Model, \S J.1\\
$m,k$ & Short-variable count and lifting depth in Layer 2 & Lemma E.1, \S J.2\\
$s_{\mathrm{unr}}$ & Unrestricted rank after lifting & Model, \S J.2\\
$M,N_G$ & Requested precision and group count & Thm.~C.1 and (C.3)\\
$l_0,P$ & First extrapolation degree and working precision & App.~C, after (C.4)\\
$J,l_1$ & Fourier cutoff and second extrapolation degree & \S\S D.1--D.2\\
$B_0$ & Bound on short-interval endpoints & Lemma E.1\\
$M',p_0$ & Short-box target and internal rounding precision & After (D.4), Lemma F.1\\
$N_p,N_f$ & Path bound and product of table periods & App.~E, \S I.1 and (J.1)\\
$D^*_5$ & Approximate period factor & Model, App.~E after $N_p$\\
\addlinespace
$c,c_s,\beta_0$ & Leading coefficient, charge per variable and flat offset & \S1 for $c$, others model\\
$T,T_{\mathrm{core}}$ & Scenario work and one core call & Model, cf.~(2.4)\\
$c_s^*,n^*$ & Equality charge and reported crossing size & Model, Section~\ref{sec:sensitivity} here\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Layer 1. Fourfold geometry}
\label{sec:wrapper}
For $g_0=N=4$ and $a_*=49$, Sections~4 and 5 of~\cite{Kiltz2026}
give $b=N^{g_0}=256$ and $\delta=g_0!N^{g_0}=6{,}144$.
With $I_3$ the identity and $\mathbf{1}$ the three-vector of ones,
the ranks in Section~5.3 are
\[
  (2N)^{2g_0}=2^{24},\qquad
  N^{3g_0}\det\!\big((a_*+1)I_3+\mathbf{1}\mathbf{1}^{\mathsf T}\big)^{g_0}
  \approx 2^{92.06}.
\]
Equation~(5.4) gives $J_{\max}=N(\delta+a_*+g_0+5)=24{,}808$ and
\[
  m_0>24J_{\max}^4=9{,}090{,}300{,}805{,}683{,}707{,}904
     \approx 2^{62.98}.
\]
This bounds a grid prime from below. The inequality
$[k:\mathbb F_q]\le (r m_0)^4$ in Section~18.1 is an \emph{upper}
bound on a field degree. Section~14.1 gives $N^{g_0s}$ chart tuples and
algebra dimension $(g_0!)^s$ for $s$ marks. These counts do not specify
the number or bit cost of operations on each tuple. The preliminary audit estimate of more than
$2^{10^6}$ bit operations for the wrapper lacks a supporting count.

\clearpage
\subsection{Layer 2. One modeled call to Lemma 2.1}
\label{sec:core}
For $n_0=256$, equation~(2.1) of~\cite{Kiltz2026} gives $n=259$,
$a=17$, $d=11$, $g=2$, $A_{\mathrm{rad}}=256$, $B=65{,}537$ and
$Y=B^g\approx 2^{32}$. Experiments C and D use $s_{\mathrm{total}}=59$,
$m=22$ and an assumed auxiliary size of $500$ bits. They approximate
some sums by their largest term and use logarithmic estimates for
precision and arithmetic costs. The following estimates are conditional.

\paragraph{Reading the precision estimates}
In Appendix~C the target $M$ enters the first extrapolation degree $l_0$,
which sets the working precision $P$. Appendix~D uses $P$ to specify a
cutoff $J$ and a second degree $l_1$ that together determine the endpoint
scale modeled by $B_0$. In Appendix~E that bound enters the lifting depth
$k$, which in turn affects the unrestricted rank $s_{\mathrm{unr}}$.
The value of $B_0$ below is a model estimate. Lemma~E.1 requires a bound
on the endpoints and does not specify that value.

\begin{enumerate}
\item \textbf{Precision.} The model gives $M=88{,}269$ bits,
$l_0=11{,}465{,}600$, $l_1=1{,}100{,}712{,}464$ and
$\log_2 B_0\approx63.0716$. Its $M'=70{,}661{,}964{,}599$ bits would
occupy about $8.23$~GiB per packed scalar, excluding storage overhead.
The further precision estimate is $\log_2 p_0\approx126.15$, with $p_0$
measured in bits. The experiment did not measure memory use.
\item \textbf{Rank, paths and periods.}
The stored $\log_2 B_0$ gives $\lceil\log_2(2B_0)\rceil=65$.
The script reports $k=9$, $s_{\mathrm{unr}}=477$ and doubled rank $954$.
Its rank multiplier $2+2(2+\log_2 6)\approx11.170$ assigns
$4{,}669.03$ bits of the exponent to the extra rank.
The paths $N_p$ and period factor $D^*_5$ together contribute
$1{,}305.07$ bits. Here $D^*_5$ is the experiment's label for a
modeled factor. The two contributions account for $85.38\%$ of
the \emph{exponent}. This share does not describe runtime.
\item \textbf{Appendix A preprocessing.}
$H_d=\lfloor4dB^2/3\rfloor=62{,}994{,}776{,}078\approx 2^{35.87}$.
The separate weight-table estimate is approximately $2^{132.33}$
arithmetic operations at $256$ bits and $2^{162.01}$ at $384$ bits.
The additive CSV row omits rational operand growth, so it cannot
establish a $2^{150}$ bit-operation lower bound at $256$ bits.
\end{enumerate}

\paragraph{Accounting check}
Let $T_{\mathrm{core}}$ denote the estimated bit operations for one call,
excluding preprocessing and Layer~1. In Figure~\ref{fig:pareto} the six
multiplicative factors contribute additively to its logarithm. At $256$ bits,
\[
\begin{aligned}
 \log_2 T_{\mathrm{core}}
 &\approx 4{,}669.03+1{,}305.07+659.03+135.23+126.15+102.66\\
 &=6{,}997.17 .
\end{aligned}
\]
At $384$ bits the unrounded entries give $8{,}695.17$ after rounding.
Summing the two-decimal CSV entries gives $8{,}695.16$.
A separate preprocessing cost adds to work in common units, so its
logarithm is excluded from both sums.

\section{Sensitivity to cost assumptions}
\label{sec:sensitivity}
Under the usual random-function heuristic, Pollard's rho takes order
$\sqrt{\ell}$ expected \emph{group operations}~\cite[Fact 3.62]{HAC}.
We use $n_0/2$ as a reference exponent, hence $128$ and $192$ at the
two sizes. Comparing it with a bit-operation exponent gives no runtime
equivalence.

\paragraph{Leading term and baseline}
Approximating $\ell$ by $2^{n_0}$, the leading term
$\exp(2\sqrt{\ln\ell\,\ln\ln\ell})$ gives exponents $87.47$ and $111.24$.
Experiment D's idealized mixed-radix baseline at $c=2$ gives $112.20$
and $140.19$, increases of $24.73$ and $28.95$ bits (Figure~\ref{fig:baremetal}).
It uses a finite search and approximate interval counts, so it provides
no proven lower bound. The core model uses different assumptions and gives
$\log_2(Y^2 N_G)$ of $135.23$ and $174.00$ (Figure~\ref{fig:pareto}).

\clearpage
\begin{table}[ht]
\centering\small
\caption{Experiment D at $c=2$. Columns headed by $n_0$ give $\log_2 T$
in each scenario. The final column gives archived binary-search estimates
in bits. Dashes denote an unquantified total.}
\label{tab:stages}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clrrrr@{}}
\toprule
Stage & Scope or assumptions & $n_0=256$ & $384$ & $512$ & Est.\ $n^*$ \\
\midrule
0 & Full construction & --- & --- & --- & --- \\
1 & One core call & $6{,}997.17$ & $8{,}695.17$ & $9{,}273.86$ & $305{,}363$ \\
2 & $c_s\approx11.17,\ \beta_0=45$ & $693.36$ & $810.70$ & $924.05$ & $5{,}724$ \\
3 & $c_s=2,\ \beta_0=20$ & $228.20$ & $272.19$ & $312.17$ & $755$ \\
3.5 & $c_s=1,\ \beta_0=20$ & $180.20$ & $216.19$ & $248.17$ & $488$ \\
3.8 & $c_s=0.5,\ \beta_0=20$ & $156.20$ & $188.19$ & $216.17$ & $372$ \\
4 & $c_s=0,\ \beta_0=0$ & $112.20$ & $140.19$ & $164.17$ & $192$ \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Reading the scenarios}
In Table~\ref{tab:stages}, Stages~2--4 denote hypothetical costs. They
combine the baseline with a charge $c_s$ in exponent bits per variable and
a flat offset $\beta_0$. The archived search for $\log_2 T<n_0/2$ bisected
the integer range $64$ to $800{,}000$. The model changes discretely.
The records do not establish which crossing came first or where the
inequality last failed. They cannot establish permanence.

\begin{figure}[ht]
\centering
\includegraphics[width=.98\linewidth]{figures/fig1_naive_vs_baremetal.pdf}
\caption{Leading terms and idealized baselines over $128\le n_0\le1{,}024$.
The dashed line is the rho reference. The vertical guides mark the two subgroup sizes.}
\label{fig:baremetal}
\end{figure}

\clearpage
\begingroup
\setlength{\intextsep}{7pt}
\begin{figure}[!ht]
\centering
\includegraphics[width=.84\linewidth]{figures/fig2_pareto_256_384.pdf}
\caption{Core cost from Section~\ref{sec:core}. Bars use integer labels and totals use unrounded entries.}
\label{fig:pareto}
\end{figure}

\paragraph{Sensitivity in two variables}
At $c=2$ and $\beta_0=0$, both values in
Table~\ref{tab:cs_boundary} ($0.329$, $0.925$) lie below $c_s=1$
in Figure~\ref{fig:phase}. The binary split line is illustrative.
CM denotes the complex multiplication comparison in~\cite[Section 1.2]{Kiltz2026}.

\begin{table}[ht]
\centering\small
\caption{Values $c_s^*$ at $\log_2 T=n_0/2$ (bits per variable). Negative entries fall outside $c_s\ge0$.}
\label{tab:cs_boundary}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
 & \multicolumn{2}{c}{$n_0=256$} & \multicolumn{2}{c}{$n_0=384$} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Coefficient & $\beta_0=0$ & $\beta_0=16$ & $\beta_0=0$ & $\beta_0=20$ \\
\midrule
$\sqrt{6}$ (CM) & $-0.128$ & $-0.442$ & $0.404$ & $0.065$ \\
$2$ (Kiltz) & $0.329$ & $-0.004$ & $0.925$ & $0.568$ \\
$\sqrt{2}$ (hypothetical) & $1.017$ & $0.662$ & $1.716$ & $1.331$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{figure}[!ht]
\centering
\includegraphics[width=.98\linewidth]{figures/fig3_c_vs_cs_phase_boundary.pdf}
\caption{Difference from $n_0/2$ at $\beta_0=0$. The black contour interpolates equal exponents.}
\label{fig:phase}
\end{figure}
\endgroup

\clearpage
\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/fig4_stage_crossover.pdf}
\caption{Exponents at two subgroup sizes and reported crossing sizes
from Table~\ref{tab:stages}. Both vertical axes use logarithmic scales.
Stage numbers distinguish scenarios, with no implied order of development.}
\label{fig:stages}
\end{figure}

\paragraph{Data and reproducibility}
Tables~\ref{tab:confidence} and~\ref{tab:lemma_a1} summarize the extended
Lean audit and archived SageMath logs. The file
\nolinkurl{exp_c_precision_slack.json} records the precision estimates.
Figure~\ref{fig:pareto} uses unrounded components from
\nolinkurl{sensitivity_results.json}. Their rounded values appear in
\nolinkurl{pareto_256_384.csv}. Figure~\ref{fig:stages} uses the rows in
\nolinkurl{crossover_table.csv}.
The submission contains the typeset results and figures. The underlying
scripts and logs are separate research records.

\section{Implications for security review}
The Lean archive establishes an existence result. Neither the finite tests
nor the modeled costs settle the explicit claims in the preprints. Independent
review of the geometric and numerical arguments remains necessary.

Figure~\ref{fig:stages} also shows why the idealized baseline cannot
support a security guarantee. With costs omitted it falls below the
reference at both sizes. Conversely, a large modeled expense for one
formulation cannot rule out other algorithms. No experiment here measures
an end-to-end computation on NIST P-256, secp256k1 or NIST P-384.
The reviewed evidence establishes no operational break of these curves
and gives no basis for predicting which curve would be affected first.
It supports continuing planned post-quantum migration in line with NIST
guidance~\cite{NIST} and supplies no independent reason for emergency
deprecation.

\end{document}